\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Finite Fields $\mathbb{F}_p$, Cyclic Multiplicative Groups, and Primitive Roots: A Self-Contained Lean~4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PrimitiveRoots.lean}, namespace \texttt{PrimitiveRoots}) establishing the complete classical structure theorem for the multiplicative group $\mathbb{F}_p^\times$ of a prime field. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) elementary prime divisibility, the extended Euclidean algorithm with Bezout identity, and constructive modular inverses; (ii) finite list partition counting, pigeonhole and bijection cardinality lemmas, positive divisor enumeration, Euler's totient function $\varphi$, and Gauss's divisor-sum identity $\sum_{d \mid n} \varphi(d) = n$; (iii) the prime residue structure \texttt{ZMod p} together with a complete proof of all field axioms for prime $p$; (iv) polynomials over an arbitrary field via Horner evaluation and synthetic division by $(X - r)$, yielding the general root bound and its specialization showing that $X^d - 1 \in \mathbb{F}_p[X]$ ($d \ge 1$) has at most $d$ roots in $\mathbb{F}_p$; (v) finite abelian groups, Lagrange's exponent theorem $a^{|G|} = 1$, and multiplicative order theory including $\mathrm{ord}(a^k) = \mathrm{ord}(a)/\gcd(k, \mathrm{ord}(a))$ and $\mathrm{ord}(ab) = \mathrm{ord}(a)\mathrm{ord}(b)$ for coprime orders; (vi) the multiplicative group $\mathbb{F}_p^\times$ of order $p - 1$, the exact divisor-order partition $\sum_{d \mid p - 1} \psi(d) = p - 1$, the root-bound inequality $\psi(d) \le \varphi(d)$, and the exact equality $\psi(d) = \varphi(d)$ for every positive divisor $d \mid p - 1$; (vii) existence of primitive roots modulo every prime $p$ (cyclicity of $\mathbb{F}_p^\times$), exact count $\varphi(p - 1)$ of primitive roots, and uniqueness of discrete logarithm exponents; (viii) an explicit discrete-logarithm group isomorphism $(\mathbb{Z}/(p-1)\mathbb{Z}, +) \simeq (\mathbb{F}_p^\times, \cdot)$ preserving identity, operation, and inverses; and (ix) classical corollaries including Fermat's Little Theorem, exact count $d$ of solutions to $u^d = 1$ for $d \mid p - 1$, the proper-divisor criterion for primitive roots, and Wilson's Theorem $(p - 1)! \equiv p - 1 \pmod{p}$. All 38 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{divLinear\_spec} using only \texttt{propext}).
\end{abstract}


\section{Introduction}

The cyclicity of the multiplicative group $\mathbb{F}_p^\times = (\mathbb{Z}/p\mathbb{Z})^\times$ for every prime $p$---equivalently, the existence of a primitive root modulo $p$---is one of the foundational theorems of elementary number theory and abstract algebra \cite{ireland1990,hardy2008,niven1991}. Its standard conceptual proof unites four pillars: the field structure of $\mathbb{F}_p$, the polynomial root bound over a field (applied to $X^d - 1$), Gauss's divisor-sum identity $\sum_{d \mid n} \varphi(d) = n$, and the multiplicative order calculus in finite abelian groups.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PrimitiveRoots.lean}, namespace \texttt{PrimitiveRoots}, 2{,}184 lines, 93{,}792 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification log and \texttt{\#print axioms} audit of 38 declarations appear in \texttt{anc/verification.log}.

\section{Number Theory, Totient Function, and Gauss's Divisor Sum}

A natural number $p$ is prime (\texttt{IsPrime p}) if $2 \le p$ and every divisor $d \mid p$ satisfies $d = 1$ or $d = p$. From this definition we derive coprimality of $p$ with non-multiples (\texttt{prime\_coprime\_of\_not\_dvd}), Euclid's lemma (\texttt{prime\_dvd\_mul}), and prime divisibility of powers (\texttt{prime\_dvd\_pow}).

We define the extended Euclidean algorithm \texttt{egcd : Nat -> Nat -> Int x Int} by well-founded recursion on its first argument and verify the Bezout identity
\[
a \cdot x + b \cdot y = \gcd(a, b) \qquad (\texttt{egcd\_spec}).
\]
Reducing the first Bezout coefficient modulo $p$ yields a constructive modular inverse \texttt{modInv p a < p} satisfying $(a \cdot \mathrm{modInv}(p, a)) \bmod p = 1$ whenever $p$ is prime and $p \nmid a$ (\texttt{modInv\_spec\_of\_prime}). We also verify the reduction identity $\gcd(k/g, n/g) = 1$ for $g = \gcd(k, n)$ and $n > 0$ (\texttt{gcd\_div\_self}).

Over finite lists of natural numbers, we develop summation (\texttt{listSum}), order-swapping (\texttt{listSum\_swap}), the squeeze lemma (\texttt{listSum\_eq\_of\_le\_of\_sum\_eq}), duplicate-free pigeonhole bounds (\texttt{nodup\_length\_le\_of\_subset}, \texttt{subset\_of\_nodup\_length\_eq}), bijection cardinality equality (\texttt{length\_eq\_of\_bij}), and fiber partition counting:
\begin{lemma}[Partition Counting]
Let $B$ be a duplicate-free list and let $\kappa : \alpha \to \beta$ satisfy $\kappa(x) \in B$ for every $x \in L$. Then
\[
\sum_{b \in B} \bigl|\{x \in L \mid \kappa(x) = b\}\bigr| = |L| \qquad (\texttt{listSum\_partition}).
\]
\end{lemma}

The positive divisors of $n$ are enumerated without duplicates in \texttt{divisors n}, satisfying $d \in \mathrm{divisors}(n) \iff 0 < d \land d \mid n$ for $n > 0$ (\texttt{mem\_divisors\_iff}). Euler's totient is defined by
\[
\varphi(d) := \bigl|\{k \in \{0, \dots, d - 1\} \mid \gcd(k, d) = 1\}\bigr| \qquad (\texttt{phi}),
\]
which satisfies $\varphi(d) > 0$ for all $d > 0$ (\texttt{phi\_pos}) and $\varphi(1) = 1$ (\texttt{phi\_one}).

\begin{theorem}[Gauss's Divisor-Sum Identity]
For every integer $n > 0$,
\[
\sum_{d \mid n} \varphi(d) = n \qquad (\texttt{gauss\_totient\_sum}).
\]
\end{theorem}
\begin{proof}
Apply \texttt{listSum\_partition} to $L = \{0, \dots, n - 1\}$, $B = \mathrm{divisors}(n)$, and key map $\kappa(k) = n / \gcd(k, n)$. For each $d \mid n$ with $g = n/d$, the mutually inverse maps $j \mapsto jg$ and $k \mapsto k/g$ establish a bijection between $\{j < d \mid \gcd(j, d) = 1\}$ and $\{k < n \mid n/\gcd(k, n) = d\}$, so \texttt{length\_eq\_of\_bij} equates the fiber cardinality to $\varphi(d)$.
\end{proof}

\section{The Prime Field $\mathbb{F}_p$ and Polynomial Root Bound}

We represent residues modulo $p$ as the structure \texttt{ZMod p} carrying a natural number \texttt{val : Nat} and proof \texttt{isLt : val < p}, with decidable equality and explicit operations \texttt{zero}, \texttt{one}, \texttt{add}, \texttt{neg}, \texttt{sub}, \texttt{mul}, \texttt{pow}, and \texttt{inv} (using \texttt{modInv}). We prove all commutative ring axioms, nontriviality $0 \ne 1$ for $p > 1$, multiplicative inverses for nonzero elements (\texttt{ZMod.mul\_inv\_cancel}), and the integral domain property $ab = 0 \iff a = 0 \lor b = 0$ (\texttt{ZMod.mul\_eq\_zero\_iff}). These are packaged into an instance \texttt{zmodField : Field (ZMod p)} of an abstract \texttt{Field} structure.

Polynomials over any field $F$ are represented as coefficient lists $P = [c_0, c_1, \dots, c_m]$ (lowest degree first) evaluated by Horner's rule (\texttt{eval}). Given a field element $r$, synthetic division by $(X - r)$ is defined recursively by
\[
\mathrm{divLinear}_F(r, c :: c' :: cs) = (\mathrm{rem} :: q,\; c + r \cdot \mathrm{rem}),
\]
where $(q, \mathrm{rem}) = \mathrm{divLinear}_F(r, c' :: cs)$, with base cases $([], 0)$ on $[]$ and $([], c)$ on $[c]$.

\begin{lemma}[Factor Theorem via Synthetic Division]
For every field $F$, polynomial $p$, and $r, x \in F$, letting $(q, \mathrm{rem}) = \mathrm{divLinear}_F(r, p)$:
\begin{enumerate}
\item $p(x) = (x - r)\,q(x) + \mathrm{rem}$ (\texttt{divLinear\_spec}),
\item $\mathrm{rem} = p(r)$ (\texttt{divLinear\_rem}),
\item $|q| = |p| - 1$ (\texttt{divLinear\_length}), and if $|p| \ge 2$ then $q$ has the same leading coefficient as $p$ (\texttt{divLinear\_getLast}).
\end{enumerate}
\end{lemma}

Remarkably, \texttt{divLinear\_spec} depends solely on the single axiom \texttt{propext}.

\begin{theorem}[Polynomial Root Bound]
Let $F$ be a field with decidable equality.
\begin{enumerate}
\item Any nonempty polynomial $p \in F[X]$ with nonzero leading coefficient and length $|p| \le d + 1$ has at most $d$ distinct roots in $F$ (\texttt{poly\_root\_bound}).
\item For every $d \ge 1$, the equation $x^d = 1$ has at most $d$ distinct solutions in $F$ (\texttt{field\_pow\_eq\_one\_roots\_le}).
\item For every prime $p$ and $d \ge 1$, any duplicate-free list of roots of $x^d = 1$ in $\mathbb{Z}/p\mathbb{Z}$ has length at most $d$ (\texttt{zmod\_pow\_eq\_one\_roots\_le}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by induction on $d$. For $d = 0$, $p$ is a nonzero constant and has no roots. For $d + 1$, if $r$ is a root in a duplicate-free root list $r :: rs$, write $p(x) = (x - r)q(x)$ via \texttt{divLinear\_spec}. Every $x \in rs$ satisfies $x \ne r$, hence $q(x) = 0$ because $F$ has no zero divisors. Since $q$ retains the nonzero leading coefficient and has length $\le d + 1$, the induction hypothesis gives $|rs| \le d$, so $|r :: rs| \le d + 1$. Parts~(2) and~(3) specialize~(1) to $X^d - 1 = [-1, 0, \dots, 0, 1]$ (\texttt{polyXdMinus1}), which has length $d + 1$ and leading coefficient $1 \ne 0$.
\end{proof}

\section{Finite Abelian Groups and Multiplicative Order}

We define an abstract \texttt{CommGroup} structure and extend it to \texttt{FinCommGroup} by equipping it with a duplicate-free exhaustive enumeration \texttt{elems : List G}. Reindexing the group product by left translation $x \mapsto ax$ cancels the total product and yields Lagrange's exponent theorem:
\[
a^{|G|} = 1 \qquad (\texttt{FinCommGroup.lagrange\_pow\_card}).
\]
The multiplicative order $\mathrm{ord}(a)$ (\texttt{FinCommGroup.ord}) is computed as the head of the filtered list of exponents $k \in \{1, \dots, |G|\}$ satisfying $a^k = 1$, which is always nonempty by Lagrange's theorem. We establish the full multiplicative order calculus:
\begin{itemize}
\item $0 < \mathrm{ord}(a) \le |G|$, $a^{\mathrm{ord}(a)} = 1$, and minimality (\texttt{ord\_pos}, \texttt{pow\_ord\_eq\_one}, \texttt{ord\_min});
\item $a^k = 1 \iff \mathrm{ord}(a) \mid k$ (\texttt{pow\_eq\_one\_iff\_ord\_dvd}) and $\mathrm{ord}(a) \mid |G|$ (\texttt{ord\_dvd\_card});
\item $\mathrm{ord}(a) = 1 \iff a = 1$ (\texttt{ord\_eq\_one\_iff});
\item $a^i = a^j \iff i \equiv j \pmod{\mathrm{ord}(a)}$ (\texttt{pow\_eq\_pow\_iff\_mod\_eq}), so the powers $1, a, \dots, a^{\mathrm{ord}(a)-1}$ are pairwise distinct (\texttt{powers\_nodup});
\item $\mathrm{ord}(a^k) = \mathrm{ord}(a) / \gcd(k, \mathrm{ord}(a))$ (\texttt{ord\_pow}), whence for $\mathrm{ord}(a) = d$ we have $\mathrm{ord}(a^k) = d \iff \gcd(k, d) = 1$ (\texttt{ord\_pow\_eq\_iff\_coprime});
\item $\gcd(\mathrm{ord}(a), \mathrm{ord}(b)) = 1 \implies \mathrm{ord}(ab) = \mathrm{ord}(a)\mathrm{ord}(b)$ (\texttt{ord\_mul\_of\_coprime}).
\end{itemize}

\section{Divisor-Order Counting, Primitive Roots, and Cyclicity}

For a prime $p$, let \texttt{UnitZMod p} denote the subtype of nonzero elements of \texttt{ZMod p}, enumerated without duplicates by \texttt{unitsList hp} of length $p - 1$. The field axioms make $\mathbb{F}_p^\times$ a finite abelian group \texttt{fpUnitsGroup hp} of cardinality $p - 1$ (\texttt{fpUnitsGroup\_card}).

For each positive integer $d$, define
\[
\psi(d) := \bigl|\{u \in \mathbb{F}_p^\times \mid \mathrm{ord}(u) = d\}\bigr| \qquad (\texttt{psi}).
\]

\begin{theorem}[Exact Divisor-Order Count and Primitive Roots]
Let $p$ be a prime.
\begin{enumerate}
\item $\sum_{d \mid p - 1} \psi(d) = p - 1$ (\texttt{sum\_psi\_eq\_pred\_p}).
\item For every integer $d > 0$, $\psi(d) \le \varphi(d)$ (\texttt{psi\_le\_phi}).
\item For every positive divisor $d \mid p - 1$, $\psi(d) = \varphi(d)$ (\texttt{psi\_eq\_phi}).
\item The number of primitive roots modulo $p$ (elements of order $p - 1$) is precisely $\varphi(p - 1)$ (\texttt{primitive\_root\_count}).
\item There exists at least one primitive root $g \in \mathbb{F}_p^\times$ (\texttt{exists\_primitive\_root}).
\item If $g$ is a primitive root modulo $p$, then every $u \in \mathbb{F}_p^\times$ equals $g^k$ for a unique $k \in \{0, \dots, p - 2\}$ (\texttt{fp\_units\_cyclic}, \texttt{fp\_units\_unique\_exp}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) applies \texttt{listSum\_partition} to \texttt{unitsList hp} using $\mathrm{ord}(u) \mid (p - 1)$. For~(2), if $\psi(d) = 0$ the bound is trivial. Otherwise pick $g \in \mathbb{F}_p^\times$ of order $d$. The $d$ powers $S = \{g^0, \dots, g^{d-1}\}$ are distinct (\texttt{powers\_nodup}) and all satisfy $x^d = 1$. By \texttt{zmod\_pow\_eq\_one\_roots\_le}, the set $R = \{u \in \mathbb{F}_p^\times \mid u^d = 1\}$ has cardinality $\le d$. Hence $|S| = |R|$ and $R = S$ by \texttt{subset\_of\_nodup\_length\_eq}. Every element of order $d$ lies in $R = S$, and by \texttt{ord\_pow\_eq\_iff\_coprime} exactly $\varphi(d)$ elements $g^k \in S$ satisfy $\mathrm{ord}(g^k) = d$. Thus $\psi(d) \le \varphi(d)$.

For~(3), combine~(1), (2), and Gauss's identity \texttt{gauss\_totient\_sum} via the squeeze lemma \texttt{listSum\_eq\_of\_le\_of\_sum\_eq}. Setting $d = p - 1$ gives~(4). Since $\varphi(p - 1) > 0$ (\texttt{phi\_pos}), (5) follows immediately. For~(6), the $p - 1$ distinct powers $g^0, \dots, g^{p-2}$ exhaust \texttt{unitsList hp} by equal cardinality, and uniqueness follows from \texttt{pow\_eq\_pow\_iff\_mod\_eq}.
\end{proof}

\section{The Discrete-Logarithm Group Isomorphism}

Fix a primitive root $g \in \mathbb{F}_p^\times$. Define the exponential map
\[
\mathrm{expHom}_g : \mathbb{Z}/(p - 1)\mathbb{Z} \to \mathbb{F}_p^\times, \qquad k \mapsto g^{k.\mathrm{val}},
\]
and the computable discrete logarithm $\mathrm{dlog}_g : \mathbb{F}_p^\times \to \mathbb{Z}/(p - 1)\mathbb{Z}$, returning the unique $k \in \{0, \dots, p - 2\}$ with $g^k = u$.

\begin{theorem}[Discrete-Logarithm Isomorphism]
For every prime $p$ and primitive root $g \in \mathbb{F}_p^\times$, the pair $(\mathrm{expHom}_g, \mathrm{dlog}_g)$ forms an explicit group isomorphism (\texttt{AddToMulIso})
\[
(\mathbb{Z}/(p - 1)\mathbb{Z},\, 0,\, +,\, -) \;\simeq\; (\mathbb{F}_p^\times,\, 1,\, \cdot,\, {}^{-1}) \qquad (\texttt{dlog\_isomorphism}).
\]
Specifically, both maps are mutual inverses (\texttt{dlog\_expHom}, \texttt{expHom\_dlog}) and preserve identities, group operations, and inverses (\texttt{expHom\_zero}, \texttt{expHom\_add}, \texttt{expHom\_neg}, and the corresponding \texttt{dlog} laws).
\end{theorem}

\section{Classical Corollaries}

The formalization closes with four classic consequences:
\begin{enumerate}
\item \textbf{Fermat's Little Theorem:} For prime $p$, $a^{p-1} = 1$ in $\mathbb{F}_p^\times$ (\texttt{fermat\_little\_theorem\_units}) and $a^p = a$ for all $a \in \mathbb{Z}/p\mathbb{Z}$ (\texttt{fermat\_little\_theorem}).
\item \textbf{Exact $d$-th Root Count:} For every positive divisor $d \mid p - 1$, the equation $u^d = 1$ has \emph{exactly} $d$ solutions in $\mathbb{F}_p^\times$ (\texttt{unit\_pow\_eq\_one\_count}).
\item \textbf{Proper-Divisor Criterion:} An element $g \in \mathbb{F}_p^\times$ is a primitive root modulo $p$ iff $g^d \ne 1$ for every proper positive divisor $d \mid p - 1$ (\texttt{is\_primitive\_root\_iff\_proper\_divisors}).
\item \textbf{Wilson's Theorem:} For every prime $p$, $(p - 1)! \bmod p = p - 1$ (\texttt{wilson\_theorem}). The case $p = 2$ is decided directly. For odd $p = 2m + 1$, picking a primitive root $g$ rewrites $\prod_{u \in \mathbb{F}_p^\times} u = g^{\sum_{k=0}^{p-2} k} = (g^m)^{p-2}$; since $(g^m)^2 = 1$ and $g^m \ne 1$ in the field $\mathbb{F}_p$, we have $g^m = -1$, and since $p - 2$ is odd, $(g^m)^{p-2} = -1$.
\end{enumerate}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{PrimitiveRoots.lean} (2{,}184 lines, 93{,}792 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 38 \texttt{\#print axioms} checks recorded verbatim in \texttt{anc/verification.log}: 37 declarations use the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, while \texttt{divLinear\_spec} uses only \texttt{propext}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Euclid's lemma & \texttt{prime\_dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Bezout identity & \texttt{egcd\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Modular inverse mod prime $p$ & \texttt{modInv\_spec\_of\_prime} & \texttt{propext, Classical.choice, Quot.sound} \\
Sum squeeze lemma & \texttt{listSum\_eq\_of\_le\_of\_sum\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Fiber partition identity & \texttt{listSum\_partition} & \texttt{propext, Classical.choice, Quot.sound} \\
Pigeonhole cardinality bound & \texttt{nodup\_length\_le\_of\_subset} & \texttt{propext, Classical.choice, Quot.sound} \\
Bijection cardinality equality & \texttt{length\_eq\_of\_bij} & \texttt{propext, Classical.choice, Quot.sound} \\
Gauss's divisor-sum identity & \texttt{gauss\_totient\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Inverse in $\mathbb{Z}/p\mathbb{Z}$ & \texttt{ZMod.mul\_inv\_cancel} & \texttt{propext, Classical.choice, Quot.sound} \\
Zero-divisor-free $\mathbb{Z}/p\mathbb{Z}$ & \texttt{ZMod.mul\_eq\_zero\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Field structure on $\mathbb{Z}/p\mathbb{Z}$ & \texttt{zmodField} & \texttt{propext, Classical.choice, Quot.sound} \\
Synthetic division identity & \texttt{divLinear\_spec} & \texttt{propext} \\
General polynomial root bound & \texttt{poly\_root\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Root bound for $X^d - 1$ over $F$ & \texttt{field\_pow\_eq\_one\_roots\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Root bound for $X^d - 1$ over $\mathbb{F}_p$ & \texttt{zmod\_pow\_eq\_one\_roots\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange exponent theorem & \texttt{FinCommGroup.lagrange\_pow\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Order minimality & \texttt{FinCommGroup.ord\_min} & \texttt{propext, Classical.choice, Quot.sound} \\
$a^k = 1 \iff \mathrm{ord}(a) \mid k$ & \texttt{FinCommGroup.pow\_eq\_one\_iff\_ord\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{ord}(a) \mid |G|$ & \texttt{FinCommGroup.ord\_dvd\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
$a^i = a^j \iff i \equiv j \pmod{\mathrm{ord}(a)}$ & \texttt{FinCommGroup.pow\_eq\_pow\_iff\_mod\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Order of a power & \texttt{FinCommGroup.ord\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Order of coprime product & \texttt{FinCommGroup.ord\_mul\_of\_coprime} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative group $\mathbb{F}_p^\times$ & \texttt{fpUnitsGroup} & \texttt{propext, Classical.choice, Quot.sound} \\
Cardinality $|\mathbb{F}_p^\times| = p - 1$ & \texttt{fpUnitsGroup\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
$\sum_{d \mid p - 1} \psi(d) = p - 1$ & \texttt{sum\_psi\_eq\_pred\_p} & \texttt{propext, Classical.choice, Quot.sound} \\
Upper bound $\psi(d) \le \varphi(d)$ & \texttt{psi\_le\_phi} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact count $\psi(d) = \varphi(d)$ & \texttt{psi\_eq\_phi} & \texttt{propext, Classical.choice, Quot.sound} \\
Count of primitive roots & \texttt{primitive\_root\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence of primitive roots & \texttt{exists\_primitive\_root} & \texttt{propext, Classical.choice, Quot.sound} \\
Cyclicity of $\mathbb{F}_p^\times$ & \texttt{fp\_units\_cyclic} & \texttt{propext, Classical.choice, Quot.sound} \\
Unique discrete-log exponent & \texttt{fp\_units\_unique\_exp} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponential homomorphism & \texttt{expHom\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
Discrete-log isomorphism & \texttt{dlog\_isomorphism} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's theorem on $\mathbb{F}_p^\times$ & \texttt{fermat\_little\_theorem\_units} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's Little Theorem & \texttt{fermat\_little\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact root count of $u^d = 1$ & \texttt{unit\_pow\_eq\_one\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Proper-divisor criterion & \texttt{is\_primitive\_root\_iff\_proper\_divisors} & \texttt{propext, Classical.choice, Quot.sound} \\
Wilson's Theorem & \texttt{wilson\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 38-declaration Lean~4.37.1 kernel axiom audit of \texttt{PrimitiveRoots.lean} (namespace \texttt{PrimitiveRoots}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}